\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Affine flats in polynomial and pairwise level sets},
 pdfauthor={Mack Grenfell},pdfsubject={Finite-field extremal combinatorics. Primarily AI-generated manuscript for review.},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Affine flats in polynomial\\and pairwise level sets\par}
\vspace{9pt}
{\large Mack Grenfell\hfill{\normalsize 21 December 2026 \quad v2}\par}
\endgroup\vspace{12pt}
\noindent
\begingroup\small\textbf{Abstract.}
For a positive-density common zero set of any number of degree-$D$ polynomials over a fixed prime field, we partition all but an arbitrarily small fraction of its points into affine flats of dimension $\Omega(n^{1/D!}\sqrt{\log n})$ with disjointly supported directions, for fixed $D\ge2$. In degree two the order $\sqrt{n\log n}$ is sharp. Without the support condition we obtain dimension $\Omega(n^{1/(D-1)!})$. For $D<p$, with the same allowance for exceptional points, each remaining point lies on a flat of dimension $\Omega((n\log n)^{1/D})$ with disjointly supported directions, also sharp. At smaller densities, for odd $p$, a line-free zero set of degree at most $p+1$ in $\F_p^n$ has at most $(p-\eps_p)^n$ points, even with additional equations formed by sums of arbitrary pair interactions over $\F_p$. We also treat pair equations taking values in a different prime field.\par\endgroup

\section{Statements}
\subsection*{Flats at positive density}
In this first result $p$ is any prime, including two. A $k$-flat in $\F_p^n$ is a translate of a $k$-dimensional linear subspace. We say its directions have disjoint supports if its direction space has a basis $d_1,\ldots,d_k$ with pairwise disjoint sets $\supp d_i=\{j:(d_i)_j\ne0\}$.

\begin{theorem}\label{power}
Fix $D\ge2$ and $0<\alpha,\eta<1$. Suppose $A\subseteq\F_p^n$ is the common zero set of any finite list of polynomials over $\F_p$ of total degree at most $D$, with $|A|\ge\alpha p^n$. For all sufficiently large $n$, a subset of $A$ of size at least $(1-\eta)|A|$ can be partitioned into $k$-flats whose directions have disjoint supports, with
\[
             k\ge c\, n^{1/D!}\sqrt{\log n}.
\]
Without the support requirement one can instead take $k\ge c\,n^{1/(D-1)!}$. The constant $c>0$ and dimension threshold depend only on $p,D,\alpha,\eta$.
\end{theorem}

The supports are disjoint within each basis. Different flats may have different direction spaces. In degree two the order $\sqrt{n\log n}$ is best possible even for a single equation of density at least $1/p$ (Proposition~\ref{sharp}). The bound has no dependence on the number of equations. For example, one may include sums of arbitrary functions of pairs of letters in the same field by taking $D\ge2(p-1)$, using interpolation in each variable.

When $D<p$ one can obtain larger flats through individual points. The flats in the next theorem may overlap.

\begin{theorem}\label{point}
Under the assumptions of Theorem~\ref{power}, suppose $2\le D<p$. For all sufficiently large $n$, at least $(1-\eta)|A|$ points of $A$ each lie in a flat contained in $A$ with disjointly supported directions and dimension at least
\[
                     c\,(n\log n)^{1/D}.
\]
Each of these points also lies in a flat contained in $A$ of dimension at least $c\,n^{1/(D-1)}$ without the support requirement. The constants depend only on $p,D,\alpha,\eta$.
\end{theorem}
Both orders are best possible for a density threshold of $1/p$ by Proposition~\ref{sharp}. For a bounded number of equations the unrestricted conclusion at every point follows from Cohen and Tal \cite[Theorem 3.5]{CT}. 

\newpage
Some exceptional points are necessary when the number of equations is unrestricted. The equations $x_1x_i=0$ for $2\le i\le n$ define the union of a hyperplane and the first coordinate axis. A flat through a point outside the hyperplane has dimension at most one, since over an odd prime field a line through that point which leaves the axis would have a second point outside the hyperplane and off the axis.

\subsection*{Line-free sets at smaller densities}
For the remaining statements fix an odd prime $p$ and write $V=\F_p^n$. A line is the set $x+\F_p d$ with $d\ne0$. For another prime $q$, possibly equal to $p$, let $W$ be a finite-dimensional $\F_q$-space. By a \emph{pair score} we mean a map
\begin{equation}\label{pair}
 F(x)=c+\sum_{i=1}^n f_i(x_i)+\sum_{i<j}f_{ij}(x_i,x_j)\in W ,
\end{equation}
where the functions are arbitrary. A vector-valued score encodes any finite list of scalar equations by taking their product space.

\begin{theorem}\label{main}
Let $A\subseteq V$ be a common zero set of one of the following two types.
\begin{enumerate}
\item A system of polynomials over $\F_p$ of total degree at most $p+1$, together with a pair score over $\F_p$. Either part may be empty.
\item A pair score over $\F_q$.
\end{enumerate}
There exists $\eps_{p,q}>0$, independent of all output dimensions, such that if $A$ contains no line then $|A|\le(p-\eps_{p,q})^n$.
\end{theorem}

At $p=5$ the first case allows arbitrary degree-six equations together with pair terms such as $x_i^4x_j^4$, imposed as separate equations. A set avoiding four-term arithmetic progressions contains no line, so the bound applies in particular to that problem within these classes. The exact description of $A$ matters. Mere containment in a zero set would allow every subset of the space.

\subsection*{Additional equations}
For each coordinate define $e_{i,a}(x)=1_{x_i=a}$, with values in $\F_q$. A scalar equation in the letters means a polynomial in these indicators. We allow additional scalar equations of arbitrary degrees with sum of degrees $h$ in the field of the score. Use $q=p$ in the first case. Ordinary scalar polynomials in $x$ over $\F_p$ also qualify, by substituting $x_i=\sum_{a\in\F_p}a e_{i,a}$. An inconsistent constant equation makes the set empty.

\begin{theorem}\label{flat}
Let $A$ be a nonempty zero set of either type in Theorem~\ref{main} with additional scalar equations of total cost $h$ as above, and set $t=\log(p^n/|A|)$. There is a constant $C=C_{p,q}>1$ such that for every integer $k\ge1$,
\[
                n\ge C^k(1+t+h)
 \quad\Longrightarrow\quad
 x+\Span(d_1,\ldots,d_k)\subseteq A
\]
for some $x$ and nonzero vectors $d_1,\ldots,d_k$ with pairwise disjoint supports.
\end{theorem}

\newpage\begin{theorem}\label{count}
In the first case of Theorem~\ref{main}, allow the additional equations of Theorem~\ref{flat}. If $t+h=o(n)$, then for every fixed $k\ge1$ there are
\[
                             p^{(k+1)n-o(n)}
\]
ordered tuples $(x,d_1,\ldots,d_k)$ with the $d_i$ linearly independent and $x+\Span(d_1,\ldots,d_k)\subseteq A$.
\end{theorem}
The count in Theorem~\ref{count} concerns arbitrary directions. For directions with disjoint supports there are at most $(1+k(p-1))^n$ choices, before specifying the start.

\subsection*{Methods and context}
We use natural logarithms unless a base is specified. All asymptotic constants can depend on the fixed primes. We often argue along a sequence of dimensions tending to infinity. In such an argument $p^{o(n)}$ and $q^{o(n)}$ are interchangeable. To obtain the line case of Theorem~\ref{flat} it suffices to exclude a sequence of line-free sets with $1+t+h=o(n)$. Indeed, if the ratio $n/(1+t+h)$ on such sets were unbounded, a subsequence would have this property.

The polynomial argument descends through mixed derivatives. The main input is the linear bound of Chen and Ye \cite[Theorem 1.1]{CY} for partition rank in terms of analytic rank. At degree $p+1$ the descent stops before order two. The remaining line restrictions are quadratic functions, so we can finish with a weighted version of the three-term progression argument of Ellenberg and Gijswijt \cite{EG}. We use Tao's symmetric formulation \cite{Tao} and give the slice rank argument explicitly.

The pair argument is separate. Rectangles across coordinate cuts reveal many scalar projections of low rank off the diagonal blocks. A simultaneous choice of diagonal blocks uses the bounded-torsion theorem of Gowers, Green, Manners and Tao \cite{GGMT}. A trilinear rank bound of Lampert \cite{La} leaves a single-coordinate sum and a small number of scalar equations. When the fields coincide the sum can be absorbed in the polynomial argument. In different characteristics a collision entropy estimate replaces that step.

\section{Large flats for systems of arbitrary fixed degree}\label{largeflats}
Cohen and Tal \cite[Theorems 3.5 and 3.6]{CT} construct subspaces of constancy and partitions into such subspaces, with bounds depending on the number of polynomials. We use their strategy of lowering the degree on parallel affine spaces. We work only on pieces with a sufficiently dense common zero set. On each such piece a rank bound for one multilinear form, with an extra input dual to the output, replaces all the top-degree conditions by a bounded list. A sparse solution to a system of linear equations gives the logarithmic gain for disjoint supports.

\subsection*{One degree at a time}
Let $P:\F_p^N\to W_0$ collect the equations of degree at most $j\ge1$ in a vector space over $\F_p$. Suppose $P^{-1}(0)$ has density at least $\beta>0$. Write $\Delta_vP(x)=P(x+v)-P(x)$. The form
\[
            T(v_1,\ldots,v_j)=\Delta_{v_1}\cdots\Delta_{v_j}P(x)
\]
is independent of $x$ and multilinear. Indeed, in the expansion of $P(x+\sum_i s_i v_i)$, inclusion-exclusion on $s_i\in\{0,1\}$ extracts the coefficient of $s_1\cdots s_j$, since the total degree is at most $j$.

A uniform cube $(x;v_1,\ldots,v_j)$ lies wholly in $P^{-1}(0)$ with probability at least $\beta^{2^j}$. For fixed first $j-1$ directions its two starts $x$ and $x+v_j$ are independent, so averaging the square of the proportion of good starts proves the bound by induction. Thus
\[
 \E_{\lambda\in W_0^*,\,v_1,\ldots,v_j}
       \exp\big(2\pi i\lambda(T(v_1,\ldots,v_j))/p\big)
      =\Pr(T=0)\ge\beta^{2^j}.
\]
By Chen and Ye \cite[Theorem 1.1]{CY} the scalar form $\lambda(T)$ in $j+1$ inputs is a sum of at most $C_{j+1}2^j\log_p(1/\beta)$ products of multilinear forms across nonempty bipartitions. In each product keep the factor on the side without $\lambda$. This gives $r\le C_{j+1}2^j\log_p(1/\beta)$ scalar forms, each of arity between one and $j$.

Suppose all the retained forms vanish on every tuple of basis vectors of a subspace $U$, with repetitions allowed. They then vanish on all tuples from $U$, so $T$ vanishes on $U^j$ by duality. On \emph{every} translate of $U$, the degree of $P$ as a polynomial function drops to at most $j-1$. To check this in small characteristic, use coordinates on the translate and reduce powers by $X^p=X$. The resulting polynomial has total degree at most $j$ and all individual exponents below $p$. For a monomial $X^a$ of total degree $j$, applying the top difference with each coordinate vector repeated $a_i$ times gives its coefficient times $\prod_i a_i!$. No other monomial contributes, and this product is a unit. This proves the drop even for $j\ge p$.

\subsection*{Choosing the directions}
We give sufficient ambient dimensions $N$ for a subspace $U$ as above of any specified dimension $m\ge1$. First construct disjointly supported generators one at a time. At step $i$ the new vector $v$ must pass the evaluations of each retained form on ordered tuples from the $i$ vectors that use $v$ at least once. A form of arity $a$ contributes equations in $v$ of total summed degree at most $a i^{a-1}$, by counting the occurrences of $v$ over all tuples. All these equations vanish at zero. By Chevalley--Warning a fresh block of $1+rj i^{j-1}$ coordinates suffices to find a nonzero common zero. Indeed the number of solutions is divisible by $p$. Thus it suffices to have
\[
                   N\ge m+rj m^j .
\]
Without the support requirement take $v$ in any complement of the preceding span. This needs only $N\ge m+rj m^{j-1}$.

\subsection*{Saving a logarithm in degree two}
When $j=2$, a sufficient bound for disjoint supports is
\begin{equation}\label{sparsecost}
                  N\ge C_p(1+r)^2 m^2/\log(2m).
\end{equation}
In fact at each step there are at most $H=2(1+r)m$ homogeneous linear conditions, from the linear forms and the two orders of each mixed bilinear evaluation. There remain at most $r$ quadratic conditions from repeated use of $v$.

Put $s=\lceil 2H\log p/\log(2m)\rceil$. We can take $(2r+1)m$ successive blocks of at most $2s$ used coordinates, while always keeping at least $N/2\ge2ms$ coordinates available before the next choice, by increasing $C_p$ in \eqref{sparsecost}. On any $M\ge2ms$ available coordinates the number of zero-one vectors of weight $s$ is at least
\[
                  \binom Ms\ge (M/s)^s\ge(2m)^s>p^H.
\]
Two have the same values under all the linear conditions. Their difference is a nonzero solution of support size at most $2s$. Remove its support and repeat, keeping the same linear conditions, until we have $2r+1$ such vectors. They are independent by disjointness. Restrict the remaining quadratic conditions to their span. Chevalley--Warning gives a nonzero common zero there, as the sum of degrees is at most $2r$. Use it as the new generator and leave all the removed coordinates out of subsequent steps. This proves \eqref{sparsecost}.

\begin{proof}[Proof of Theorem~\ref{power}]
Put $\beta=\alpha\eta$ and $L=1+\log_p(1/\beta)$. For a target $k$ let $N_0=k$. In the disjoint case use the recursion
\[
 N_1=\lceil CL k\rceil,\qquad
 N_2=\left\lceil CL^2N_1^2/\log(2N_1)\right\rceil,\qquad
 N_j=\lceil CL N_{j-1}^{j}\rceil\quad(3\le j\le D).
\]
In the unrestricted case take $N_j=\lceil CL N_{j-1}^{\max(1,j-1)}\rceil$ for $1\le j\le D$. The preceding bounds apply throughout for $C$ depending only on $p,D$.

Start with $n\ge N_D$. At degree $j$ discard any current affine space on which $A$ has relative density below $\beta$. In each remaining space use the construction with $m=N_{j-1}$, and partition into all translates of the resulting direction space. On every child the degree bound has fallen by one. In the disjoint case use the chosen basis as coordinates on the next space. Two linear combinations using disjoint sets of basis vectors still have disjoint supports in the original coordinates.

At degree zero retain exactly the pieces on which all constants vanish. These are $k$-flats contained in $A$. All discarded pieces across all levels are disjoint, so they contain at most $\beta p^n\le\eta|A|$ points of $A$ in total. This accounts for the density even when different pieces use unrelated decompositions.

For fixed parameters the first recursion gives
$N_D\ll(k^2/\log(2k))^{D!/2}$, and the second gives $N_D\ll k^{(D-1)!}$. Choosing $k$ to be the integer part of a sufficiently small constant times the desired bound proves the theorem, after decreasing $c$ to absorb rounding.
\end{proof}

\begin{proposition}\label{sharp}
For every fixed $D\ge2$ and prime $p$, and all sufficiently large $n$, some single equation of degree at most $D$ has density at least $1/p$ and contains no flat of dimension greater than $C_{p,D}(n\log n)^{1/D}$ with disjointly supported directions. The same example admits no flat of dimension greater than $C_{p,D}n^{1/(D-1)}$ with unrestricted directions.
\end{proposition}
\begin{proof}
Take a uniform polynomial function of degree at most $D$. Restriction to a fixed affine $k$-frame gives a uniform polynomial function of degree at most $D$ in $k$ variables, since this linear restriction has a right inverse by affine projection. The reduced monomials form a basis by univariate interpolation in successive coordinates. Thus for the restriction to be constant, at least the $\binom{k}{D}$ independent coefficients of squarefree monomials of degree $D$ must vanish. There are at most $p^n(1+k(p-1))^n$ ordered frames with disjoint supports, by choosing the start and at most one active direction at each coordinate. Hence the probability of a constant restriction is at most
\[
          p^n(1+k(p-1))^n p^{-\binom{k}{D}}
\]
after summing over the frames. This tends to zero for $k=\lceil C_{p,D}(n\log n)^{1/D}\rceil$ with large enough constant. For unrestricted directions there are at most $p^{(k+1)n}$ frames. Thus the same calculation with $k=\lceil C_{p,D}n^{1/(D-1)}\rceil$ gives a vanishing failure probability for $D>2$. For $D=2$ use the ambient dimension bound. Subtract a most frequent value of a polynomial avoiding both kinds of constant restriction. A larger flat would contain a forbidden $k$-flat by taking a subset of its basis.
\end{proof}

\section{Cubes with vertex-dependent conditions}\label{cube}
Let $B\subseteq V$ have size $p^{n-o(n)}$. At each $z\in B$ prescribe at most $r=o(n)$ scalar multilinear forms on between one and $D$ copies of $V$, with fixed $D$. Their coefficients may depend arbitrarily on $z$. A list of directions passes the prescriptions at $z$ if every prescribed form vanishes on every ordered choice of arguments from the list, repetitions allowed. A cube $(x;u_1,\dots,u_j)$ is admissible if every vertex
$z=x+\sum_{i\in I}u_i$, $I\subseteq\{1,\ldots,j\}$, lies in $B$ and the direction list passes the prescriptions at every vertex. We allow dependent directions.

\begin{lemma}\label{cubes}
For fixed $j\ge0$ there are $p^{(j+1)n-o(n)}$ admissible cubes.
\end{lemma}
\begin{proof}
The base case is $|B|$. Fix a list $U$ of $j-1$ directions and let $S_U$ be the set of admissible starts. For $x,y\in S_U$ append $u_j=y-x$. The two halves already pass all tests using only the original directions. Each new test in the first half involves $y-x$ at least once and is polynomial of degree at most $D$ in $y$, with coefficients depending on $x$. All vanish when $x=y$. The other half has the same description with the variables reversed.

Over $\F_p$ multiply the indicators $1-H^{p-1}$ over all new scalar tests $H$ in the first half. As a matrix on $S_U\times S_U$ this has rank at most
\[
 L=\binom{n+d}{n},\qquad d=(p-1)D\,2^{j-1}j^D r,
\]
by expanding in the $y$ monomials alone. This holds even when the list changes with $x$. Here $L=p^{o(n)}$ since $\log L\le d\log(e(1+n/d))$ for $d>0$. The second half has the same rank bound. An entrywise product has rank at most the product of ranks, by multiplying expansions into separated terms. Thus the admissibility matrix has rank at most $L^2$.

Swapping $x,y$ exchanges the halves and negates the last direction, preserving all vanishing conditions. The matrix is symmetric with ones on the diagonal. In the graph of its off-diagonal ones, an independent set gives an identity submatrix and has size at most $L^2$. Selecting vertices preceding every neighbour in a random ordering gives expected size $\sum_v(1+\deg v)^{-1}$. Cauchy--Schwarz therefore bounds the number of ones, diagonal included, below by $|S_U|^2/L^2$. Summing over $U$ gives at least
\[
     p^{-(j-1)n}L^{-2}\left(\sum_U|S_U|\right)^2
                         =p^{(j+1)n-o(n)}
\]
admissible cubes by induction.
\end{proof}

\section{From derivatives to three points}\label{poly}
First omit the pair score. Write $P:V\to W_0$ for the list of polynomials of degree at most $p+1$, with $W_0$ an $\F_p$-space. Suppose $A\subseteq\{P=0\}$ has size $p^{n-o(n)}$. In this section $A$ can be any such subset until the final step.

\step{Descent}
Let $T_j(x;v_1,\ldots,v_j)$ be the coefficient of $t_1\cdots t_j$ in the formal polynomial $P(x+\sum t_i v_i)$. This is symmetric and multilinear in the directions. Write $\Delta_v P(x)=P(x+v)-P(x)$. For $3\le k\le p+1$,
\begin{equation}\label{taylor}
 \Delta_{u_1}\cdots\Delta_{u_k}P(x)=
 \sum_{\substack{a_i\ge1\\\sum_i a_i\le p+1}}
 \frac{T_{\sum_i a_i}(x;u_1^{[a_1]},\ldots,u_k^{[a_k]})}{\prod_i a_i!},
\end{equation}
where brackets indicate repetitions. Inclusion-exclusion retains exactly the monomials with all $k$ exponents positive. Substituting a sum of $a_i$ fresh variables for $t_i$ multiplies the relevant coefficient by $\prod_i a_i!$. Each $a_i\le p+2-k\le p-1$, so these factorials are units.

Start with $B=A$ and no prescriptions. Descend through $k=p+1,p,\ldots,3$. Before stage $k$, every $T_j(x)$ with $j>k$ vanishes on every ordered tuple from any list passing the current prescriptions at $x\in B$. The number of prescriptions at each surviving vertex is uniformly $o(n)$ and their arities are at most $p+1$. On each admissible $k$-cube the left side of \eqref{taylor} vanishes, and on the right only the term with every $a_i=1$ can survive. Hence $T_k(x;u_1,\ldots,u_k)=0$ on these cubes.

By Lemma~\ref{cubes} their density $\delta$ among all cubes is $p^{-o(n)}$. Keep the starts in $B$ where the zero probability of $T_k(x)$ on independent uniform directions is at least $\delta/2$. There are at least $(\delta/2)p^n$ such starts, by averaging. At each one the scalar multilinear form
\[
              (\lambda,u_1,\ldots,u_k)\longmapsto
                   \lambda(T_k(x;u_1,\ldots,u_k))
\]
with $\lambda\in W_0^*$ has bias at least $\delta/2$, since averaging the additive character over $\lambda$ gives exactly the zero indicator. By \cite[Theorem 1.1]{CY} it is a sum of at most $C_{k+1}\log_p(2/\delta)=o(n)$ products of multilinear forms across nonempty bipartitions of the inputs. In each product prescribe the factor on the side without $\lambda$. The enlarged list forces $T_k(x)$ to vanish on all tuples from any passing list, by testing against every $\lambda$. This proves the induction, with only a fixed number of stages.

\step{The line restriction}
We obtain $B\subseteq A$ of size $p^{n-o(n)}$. At $x\in B$, if $d$ passes the final prescriptions, $s\mapsto P(x+sd)$ is quadratic or lower \emph{as a function on $\F_p$}. Indeed the coefficients of $s^j$ for $3\le j\le p-1$ vanish by dividing $T_j(x;d,\ldots,d)$ by $j!$. The last two powers reduce by $s^p=s$ and $s^{p+1}=s^2$. No division by $p!$ is needed. Thus if $x,x+d,x-d\in B$, the three distinct parameters $0,1,-1$ force the whole line into $\{P=0\}$.

\step{A weighted diagonal tensor}
Now assume $A$ is exactly the common zero set of $P$ and scalar equations $g_i$ in the letters over $\F_p$ of summed degrees $h=o(n)$. If $A$ contains no line, define the following tensor on $B^3$ over $\F_p$.
\begin{align*}
 T(x,y,z)&=1_{y+z=2x}M(x,y),\\
 M(x,y)&=\prod_{H\text{ at }x}(1-H(d,\ldots,d)^{p-1})
 \prod_{i,\ s\in\F_p}(1-g_i(x+sd)^{p-1}),\qquad d=y-x .
\end{align*}
The tensor is diagonal with every diagonal entry one. Indeed an off-diagonal nonzero entry would give a full line by the line restriction and the second product. For each $x$ this matrix is polynomial in $y$ of degree at most
$(p-1)(p+1)r+p(p-1)^2h=o(n)$, where $r$ bounds the final prescription count. Each indicator of a letter is represented by a polynomial of degree $p-1$. Expanding in $y$ gives $\rk M=p^{o(n)}$.

Recall that a slice is a function of one slot times a function of the other two. The slice rank of a three-tensor is the minimum number of slices in a sum expressing it. The diagonal tensor here has slice rank $|B|$. Indeed if a representation has $r_x,r_y,r_z$ slices isolated in the three slots with sum less than $|B|$, choose a vector orthogonal to the $x$ factors of the first kind with at least $|B|-r_x$ nonzero coordinates. Such a vector exists by projecting its solution space onto a set of independent coordinates and prescribing ones there. Contracting against it gives a diagonal matrix of rank at least $|B|-r_x$, but the remaining slices give rank at most $r_y+r_z$.

The progression tensor alone is $\prod_i(1-(y_i+z_i-2x_i)^{p-1})$. In each monomial one slot has degree at most $(p-1)n/3$. Grouping by the monomial in such a slot gives slice rank at most
\[
                 3\left(s^{-(p-1)/3}\sum_{j=0}^{p-1}s^j\right)^n
                  \qquad(0<s<1).
\]
Indeed every exponent in that slot is at most $p-1$, so weighting by $s$ bounds the number of monomials. The base is below $p$ for some $s<1$ since its derivative at one is positive. Multiplication by a separated term $a(x)b(y)$ preserves the slice property for every isolated slot. Thus $\rk M$ times this bound suffices for $T$, contradicting $|B|=p^{n-o(n)}$. This proves the line assertion for polynomial systems with additional scalar equations.

\section{Sharp dimensions through individual points}\label{high}
\begin{proof}[Proof of Theorem~\ref{point}]
It suffices to find one point admitting both types of flat in any subset $B_0\subseteq A$ of size at least $\eta\alpha p^n$. Otherwise take $B_0$ to be the set of points failing one or both conclusions. Only the selected point must lie in $B_0$. The two flats will lie in $A$.

\step{Quantitative prescriptions}
Use the descent of Section~\ref{poly}, starting with $B_0$ and now running from order $D$ through order one. In \eqref{taylor} replace the degree bound $p+1$ by $D$. Even for a single direction, each multiplicity is at most $D<p$, so the same identity holds throughout.

We record how many prescriptions are needed at the surviving points. At the first stage the cube density is bounded below by a positive constant, so only $O(1)$ forms are added. At every subsequent stage both the negative log of the current density and the number of prescriptions are bounded by a fixed power of $\log(2n)$ times a constant. Indeed, in Lemma~\ref{cubes} the matrix estimate gives $\log L\ll_D (1+r)\log(2n)$ with the fixed field understood. For a current set of density $\gamma$, each step of its cube induction squares the previous lower bound on cube density and divides by at most $L^2$. Thus for fixed order the negative log of the final cube density is
\[
                   O_{p,D}\big(\log(1/\gamma)+(1+r)\log(2n)\big).
\]
The averaging and rank bounds at this stage give the same estimate up to a constant factor for the new negative log density and the number of added forms. There are only $D$ stages.

Choose a surviving point $x$. Its forms of arity $D$ number $O(1)$, since they can be added only in the first stage. All the remaining forms together number $O((\log(2n))^{C_D})$. If a list of directions passes these prescriptions at $x$, every $T_j(x)$ for $1\le j\le D$ vanishes on the span of the list by multilinearity. On every vector $v$ in the span the coefficients $T_j(x;v,\ldots,v)/j!$ therefore vanish. This puts the whole affine flat through $x$ in $P^{-1}(0)=A$.

\step{Extending the list}
Target a dimension $m$ of either order in the theorem. Each extension requires evaluating the prescribed forms on tuples using the new vector at least once. Separate the equations involving that vector once from those involving it repeatedly. The first group consists of at most $H=C_1 m^{D-1}$ homogeneous linear equations, and the second group has summed degree at most $J=C_1 m^{D-2}$. Indeed an arity-$a$ form gives at most $a m^{a-1}$ linear conditions and, for $a\ge2$, at most $\binom a2 m^{a-2}$ nonlinear ones of degree at most $a$. The powers of $\log(2n)$ from arities below $D$ are absorbed by the missing factor of $m$ for either choice of target. The integer $C_1$ may be chosen independently of the fixed positive multiplier in $m$ by taking $n$ sufficiently large afterwards.

For unrestricted directions take $m=\lfloor c n^{1/(D-1)}\rfloor$. In a complement of the preceding span the number of variables is at least $n-m+1>H+J$ for small $c$. Chevalley--Warning supplies each new nonzero vector.

For disjoint supports take $m=\lfloor c(n\log n)^{1/D}\rfloor$ and
\[
                    s=\left\lceil B m^{D-1}/\log(2m)\right\rceil .
\]
Choose $B$ large in terms of $C_1,p$, then $c$ small so that $4ms\le n$. At each step at least $M\ge n/2$ coordinates are still unused if each previous support has size at most $2s$. Partition the binary vectors of weight $s$ there by all their linear values. One class $\mathcal B$ has size at least
\[
          p^{-H}\binom Ms\ge p^{-H}(2m)^s\ge\exp(m^{D-1}).
\]
On this class use the matrix
\[
        K(u,v)=\prod_g (1-g(u-v)^{p-1})
\]
over the remaining nonlinear conditions $g$. Its diagonal is one. Expanding in $v$ gives rank at most $\binom{n+\ell}{\ell}$, where $\ell=\lfloor(p-1)J\rfloor$. The log of this bound is $O(m^{D-2}\log(2n))=o(m^{D-1})$. Hence the matrix cannot be the identity. An off-diagonal one gives a nonzero vector $u-v$ of support at most $2s$ satisfying both sets of conditions. This completes the construction.
\end{proof}

\section{Completing the matrices of a pair score}\label{completion}
The pair argument begins with a reduction that works even when the set used to obtain it is only a subset of a fibre.

\begin{proposition}\label{reduce}
Let $A\subseteq\{F=0\}$ have density $\alpha=p^{-o(n)}$, with $F$ as in \eqref{pair}. There is a subset $S\subseteq V$ defined by $o(n)$ linear equations in the letters over $\F_q$ with $|A\cap S|=p^{n-o(n)}$. On $S$ the condition $F=0$ is equivalent to the conjunction of
\begin{enumerate}
\item $o(n)$ scalar equations of degree at most two in the letters over $\F_q$, and
\item a single equation $G(x)=c_0$, where $G(x)=\sum_i G_i(x_i)$ in an abelian group. For odd $q$ the group can be taken to be an $\F_q$-space.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $b=p-1$ and $E=\bigoplus_{i=1}^n\F_q^b$. Encode each letter by zero or one of the $b$ unit vectors, writing $u(x)$ for the concatenation. Subtracting the two one-coordinate restrictions from each pair function and adding back its constant gives $F=P\circ u$ with $P$ quadratic on $E$ having only cross-block quadratic terms. Let
\[
 B(u,v)=P(u+v)-P(u)-P(v)+P(0)
\]
be its symmetric bilinear polar map and $M_\lambda$ the matrix of $\lambda B$ for $\lambda\in W^*$.

\step{Ranks across a cut}
For every split $I,J$ take independent uniform strings $x_I,x'_I,y_J,y'_J$. By Cauchy--Schwarz twice the four corners of their rectangle belong to $A$ with probability at least $\alpha^4$. Indeed the probability is the mean over the two rows of the square of their common column density, and the mean common density is at least $\alpha^2$. On this event $B(X,Y)=0$ for $X=u(x_I)-u(x'_I)$, $Y=u(y_J)-u(y'_J)$ extended by zero. Consequently
\[
        \E_\lambda\E_{X,Y}\exp(2\pi i X^tM_\lambda Y/q)\ge\alpha^4.
\]
We identify residues with integer lifts inside the exponential.

If the cross matrix has rank $r$, the inner mean is in $[0,\exp(-c_{p,q}r)]$. To see this, the characteristic function of a block difference is a squared modulus, bounded by some $\theta<1$ at nonzero frequencies since the letters include zero and a basis. For fixed $Y$, the product of these factors is bounded by the probability that the cross matrix times $Y$ vanishes on a random selection of row blocks, retained independently with probability $1-\theta$.

For a selected system of rank $k$, its probability of vanishing over $Y$ is at most $\eta^{k/b}$, where $\eta<1$ is the largest atom of any nonzero scalar projection of a block difference. Indeed the successive column-block rank increases sum to $k$ and each is at most $b$. Reveal the blocks of $Y$ in reverse order. At each positive increase a nonzero scalar functional on that block is prescribed by projecting modulo preceding columns. From $r$ independent rows take one per represented block, giving at least $r/b$ independent retention trials. The selected rank is at least the number retained among these rows. Averaging gives the bound
$(\theta+(1-\theta)\eta^{1/b})^{r/b}$.
Hence for every cut a fraction at least $\alpha^4/2$ of the labels have cross rank at most $h_0=\log(2/\alpha^4)/c_{p,q}=o(n)$.

\step{From a typical cut to all cuts}
For fixed $\lambda$ let $m$ be the maximum cross rank over all cuts. Choose an invertible $m$-minor on disjoint sets of row and column blocks. On a fair random cut the submatrix retaining rows on the first side and columns on the second has expected rank at least $m/4$. Before cutting columns the retained rows have expected rank $m/2$. Conditional on those rows a column basis retains half its elements in expectation. The retained minor uses at most $2m$ independent bits and each changes its rank by at most $b$. Thus the bounded differences inequality gives probability at most $\exp(-c_bm)$ of cross rank below $m/8$ when $m>0$. Averaging over cuts and excluding labels with $m>8h_0+C_b\log(4/\alpha^4)$ for large $C_b$ gives a set $\mathcal S\subseteq W^*$ of density at least $\alpha^4/4$ with $m=o(n)$ uniformly.

\step{Block completion}
For $\lambda\in\mathcal S$ write $M=M_\lambda$ and choose scalar row and column lists $R,C$ of a maximum disjoint-block minor. Then
\[
                  M[:,C]\,M[R,C]^{-1}M[R,:]
\]
has rank $m$ and agrees with $M$ on every entry in distinct blocks outside those used by $R,C$. Otherwise a nonzero Schur complement entry would enlarge the minor. For $m=0$ use the zero matrix. Absorb the diagonal-block discrepancies outside the at most $2m$ used blocks in a block diagonal matrix $D_\lambda$. The remaining discrepancies are supported on at most $2bm$ rows and as many columns. Hence $\rk(M-D_\lambda)\le m+4bm$. Since $M$ is symmetric, $\rk(D_\lambda-D_\lambda^t)=o(n)$, so only $o(n)$ blocks can be nonsymmetric. Replace those blocks by zero at additional cost $o(n)$ in rank.

\step{Making the completion linear}
Form $\Gamma=\{(\lambda,D_\lambda):\lambda\in\mathcal S\}$ in the product of $W^*$ and the space of symmetric block diagonal matrices. Two sums of two graph points with the same first coordinate have second coordinates differing by a matrix of rank $o(n)$ by linearity of $M_\lambda$. There are only $q^{o(n)}$ such block diagonal matrices, since each has $o(n)$ nonzero blocks of bounded size. Therefore
\[
                     |\Gamma+\Gamma|\le |W^*|q^{o(n)}
                                     =|\Gamma|q^{o(n)}.
\]
By Gowers, Green, Manners and Tao \cite[Theorem 1.1]{GGMT}, $\Gamma$ is covered by $q^{o(n)}$ cosets of a subgroup $H$ with $|H|\le|\Gamma|$. The ambient group is killed by $q$ (one can also use exponent four when $q=2$), and $H$ is linear since $q$ is prime. Some coset contains $|W^*|q^{-o(n)}$ graph points with distinct first coordinates. Thus the kernel of the projection on $H$ has size $q^{o(n)}$. Split $H$ linearly over its first projection and partition that coset into $q^{o(n)}$ affine graphs. One still contains $|W^*|q^{-o(n)}$ original graph points. Subtract one such point from the others, including itself, and extend the linear part to all of $W^*$. This gives a linear map $D$ into symmetric block diagonal matrices with
\[
            \rk(M_\lambda-D(\lambda))=o(n)
\]
for a fraction $q^{-o(n)}$ of all labels.

\step{Removing the residual bilinear form}
The trilinear form $u^t(M_\lambda-D(\lambda))v$ has bias $q^{-o(n)}$ since averaging over $u,v$ gives $q^{-\rk(M_\lambda-D(\lambda))}$. Lampert \cite[Theorem 1.2]{La} bounds its slice rank by $O(1+a+\log_q(1+a))$ for analytic rank $a$, the negative base-$q$ logarithm of the bias. Thus it is a sum of $o(n)$ products with one singleton linear factor each. Kill all such factors by restricting $u,v$ to a common subspace $U\le E$ of codimension $o(n)$, and $\lambda$ to $L\le W^*$ of codimension $o(n)$. On $U$ the polar form of every $\lambda P$ with $\lambda\in L$ agrees with $D(\lambda)$.

Choose a coset $a+U$ containing encodings of at least $|A|q^{-o(n)}$ points in $A$. Its preimage is $S$. Membership in that coset and the equations $\lambda P=0$ for a basis of a complement to $L$ give the advertised linear and quadratic tests. It remains to express the equations for a basis of $L$.

When $q$ is odd, subtract $\frac12 u^tD(\lambda)u$ from $\lambda P(u)$. The difference has zero polarization on $U$, hence is affine on $a+U$. Extend its linear part to $E$. The subtracted term is a sum of functions on individual blocks.

When $q=2$, lift the bits to $0,1$ and work modulo four. For a symmetric binary matrix $D=D(\lambda)$ put
\[
 Q_D(u)=\sum_i D_{ii}\widetilde u_i+
           2\sum_{i<j}D_{ij}\widetilde u_i\widetilde u_j\pmod4 ,
\]
where the indices now run over scalar coordinates. Its polarization is $2u^tDv$ modulo four, since the lift of a binary sum is the sum of the lifts minus twice their product. Thus $2\lambda P-Q_D$ is affine on $a+U$ into $\mathbb Z/4$. Its additive part takes even values and extends to $E$ by extending a binary linear functional. Again $Q_D$ is additive across blocks. The equation $2\lambda P=0$ modulo four is equivalent to $\lambda P=0$ modulo two. Taking one component per basis member of $L$ and absorbing constants gives the claimed additive score in both cases.
\end{proof}

\step{Combining the two systems}
Assume $q=p$ and $1+t+h=o(n)$. Apply Proposition~\ref{reduce} using the entire set $A$ including its polynomial and additional scalar constraints. On the selected coset the additive score has components of degree at most $p-1$ in the original variables by univariate interpolation. Consequently $A\cap S$ is exactly a polynomial system of degree at most $p+1$ together with scalar equations of summed degree $o(n)$ in the letters. The coset equations count towards this last cost. Section~\ref{poly} gives a line in $A\cap S$. This proves the first case of the line assertion.

\section{Scores in a different characteristic}
We need a bound on the entropy of a sum of independent random variables with a large atom. All entropies in this section use natural logarithms.

\begin{lemma}\label{collision}
Let $Z=\sum_i Z_i$ in an abelian group, where the $Z_i$ are independent and each is uniform on a list of $p$ entries allowing repetitions. If $Q=\sum_z\Pr(Z=z)^2$, then $H(Z)\le p\log(1/Q)$.
\end{lemma}
\begin{proof}
Let $Z'$ be an independent copy, realized with independent uniform indices, and put $\mathcal E=\{Z=Z'\}$. Conditional on this event the common value has probabilities $a_z^2/Q$ with $a_z=\Pr(Z=z)$. Jensen's inequality gives
\[
 H(Z\mid\mathcal E)=\log Q+
        2\sum_{a_z>0}(a_z^2/Q)\log(1/a_z)
 \le\log(1/Q).
\]
Reveal the set $J$ of positions with identical indices and both indices outside $J$. The event $\mathcal E$ is then determined. The common indices in $J$ are still independent uniform, also after conditioning on the event. Thus with $h(J)=H(\sum_{i\in J}Z_i)$ evaluated under the original independent law,
\[
 H(Z\mid\mathcal E)\ge\E[h(J)\mid\mathcal E].
\]
Each $i$ belongs to $J$ with conditional probability at least $1/p$. Indeed $\Pr(i\in J,\mathcal E)=Q_{-i}/p$ where $Q_{-i}$ is the collision probability without summand $i$, and $Q\le Q_{-i}$ since averaging translates contracts the squared Euclidean norm.

The set function $h$ is increasing and has decreasing marginal gains. Adding $i$ increases entropy by the mutual information of $Z_i$ with the new sum, and further independent noise can only reduce that information. For any fixed ordering, writing $[i]=\{1,\ldots,i\}$, this gives
\[
                h(J)\ge\sum_{i\in J}(h([i])-h([i-1])).
\]
The conditional expectation on the right is at least $H(Z)/p$. This proves the lemma.
\end{proof}

\step{Recovering a line from equal labels}
Assume $1+t+h=o(n)$ in the second case. Apply Proposition~\ref{reduce} and write $A'=A\cap S$. Thus $A'$ has size $p^{n-o(n)}$ and is given by one additive level $G=c_0$ and scalar letter equations over $\F_q$ of summed degree $h'=o(n)$. For uniform $U\in V$ the atom at $c_0$ has mass at least $p^{-o(n)}$, so $H(G(U))=o(n)$ by Lemma~\ref{collision}. Take $X$ uniform in $A'$ and $R$ uniform on $V$, independently. Use the label
\[
                 \mathcal L=(G(X+jR))_{1\le j\le p-2}.
\]
Each $X+jR$ is uniform, so $H(\mathcal L\mid R)\le (p-2)H(G(U))=o(n)$.

Fix $R=r$ and a label. For two words $x,y=x+d$ in the class with $d_i\in\{0,r_i\}$ for all $i$ we have
\begin{equation}\label{switch}
 G(x+(j+1)d)-G(x+jd)=G(y+jr)-G(x+jr).
\end{equation}
Indeed each coordinate contributes zero on both sides or has identical arguments on the two sides. The right side is zero for $0\le j\le p-2$, including $j=0$ by the level equation. Thus $G=c_0$ along the whole line.

\step{The matrix bound}
For each coordinate with $r_i\ne0$ use the matrix over $\F_q$ with entries $1_{b=a}-1_{b=a+r_i}$ indexed by $\F_p$. Its kernel consists of constants since addition by $r_i$ is a single cycle. At the other coordinates use the identity. The tensor product has rank $p^{n-m}(p-1)^m$ where $m=|\supp r|$. Restrict it to the class, and multiply entrywise by the indicator that all scalar equations vanish on every $x+j(y-x)$, $2\le j\le p-1$.

The indicator has rank $q^{o(n)}$. For each equation $g$ and each indicated $j$ use the factor $1-g(x+j(y-x))^{q-1}$. Each letter indicator is a function of the pair $(x_i,y_i)$. On expanding, every term depends on at most $(p-2)(q-1)h'=o(n)$ coordinate pairs. The span in $y$ is generated by products of indicators supported on that many coordinates, of dimension at most $\sum_{\ell\le (p-2)(q-1)h'}\binom n\ell p^\ell=q^{o(n)}$.

In the absence of a line the resulting matrix is the identity by \eqref{switch}, since its diagonal is one. Thus the class has size at most $p^{n-m}(p-1)^m q^{o(n)}$, uniformly. Taking conditional entropy, using $H(X\mid R)=n\log p-o(n)$ and $\E m=n(p-1)/p$, yields
\[
 n\log p-o(n)
 \le H(\mathcal L\mid R)+H(X\mid R,\mathcal L)
 \le n\log p-\frac{p-1}{p}n\log\frac p{p-1}+o(n),
\]
a contradiction. This proves the line assertion in the second case as well. For $h=0$ it gives Theorem~\ref{main} for large $n$. In the remaining bounded positive dimensions any line-free set misses at least one point, so reducing the saving constant gives the assertion for all $n$.

\section{Disjoint supports and counting}
\begin{proof}[Proof of Theorem~\ref{flat}]
Let $D_0\ge1$ be such that dimension at least $D_0(1+t+h)$ guarantees a line in either class. This exists by the exclusion of sequences proved above. Write $w=1+t+h$ and choose a block of
\[
                    m=\lceil D_0(1+t+\log 2+h)\rceil\le D_1 w
\]
coordinates for a fixed $D_1$. Suppose $n\ge m$. Averaging over fixings of the other coordinates, a fraction at least $e^{-t}/2$ give slices of density at least $e^{-t}/2$. Fixing coordinates preserves both classes and does not increase the scalar degree cost. Each such slice contains a line.

There are fewer than $p^{2m}$ choices of a start and nonzero step in the block. Some fixed line therefore works for a set $A_1$ of exterior words of density at least $e^{-t}/(2p^{2m})$. Take $A_1$ to consist of \emph{all} exterior words for which this line works. It is the intersection of the $p$ systems obtained by fixing the block successively at the points of the line. It belongs to the same class with cost $h_1\le ph$ and log density loss $t_1\le t+\log 2+2m\log p$. Consequently
\[
                   1+t_1+h_1\le D_2w
\]
for some fixed $D_2$. Choose $C\ge D_1+D_2+1$. For $n\ge C^k w$ we have $n-m\ge C^{k-1}(1+t_1+h_1)$. Induct on $k$, using a point for dimension zero. The product of the chosen line with the flat in $A_1$ gives the required flat, since the new direction is supported entirely on the chosen block.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{count}]
Use Proposition~\ref{reduce} once, as in the common-characteristic deduction. We have a subset $A'\subseteq A$ of density $\alpha'=p^{-o(n)}$ defined entirely by polynomials of degree at most $p+1$ and scalar letter equations of summed degree $h'=o(n)$. This reduction precedes any random affine map, since such maps need not preserve the form of a pair score.

Take
\[
             m=\left\lceil C^k\big(1+\log(2/\alpha')+(p-1)h'\big)\right\rceil=o(n).
\]
For large $n$ a uniform affine injection from $\F_p^m$ to $V$ pulls $A'$ back to a set of density at least $\alpha'/2$ with probability at least $\alpha'/2$. Degrees of the ordinary polynomials do not increase. Each old letter indicator pulls back to a polynomial of degree at most $p-1$, so the scalar equations have total cost at most $(p-1)h'$ after substitution into the new letters. Theorem~\ref{flat} applies. Hence with probability at least $\alpha'/2$ the pullback contains an ordered affine $k$-frame together with its entire flat.

The number of ordered affine $k$-frames in dimension $a\ge k$ is
\[
                       N_a=p^a\prod_{i=0}^{k-1}(p^a-p^i).
\]
Each frame downstairs maps uniformly to a frame upstairs by affine symmetry. Comparing expected counts shows that $A'$ contains at least $(\alpha'/2)N_n/N_m=p^{(k+1)n-o(n)}$ frames with their flats. The trivial upper bound is $N_n$.
\end{proof}

\subsection*{Provenance and verification}
AI systems generated the mathematical arguments and the manuscript. No human review or formal verification of the full proofs is recorded. The Lean file \texttt{FlatSteps.lean} verifies the sparse linear kernel argument, preservation of disjoint supports under substitution and the nonzero solution step from Chevalley--Warning. The file \texttt{LineSteps.lean} verifies the quadratic three-point implication, the binary polarization formula modulo four and the additive identity \eqref{switch} with its propagation along the line. The degree descents, analytic rank inputs, matrix completion, entropy estimates and asymptotic conclusions remain outside that formalization.

The \href{https://github.com/macklpgr/affine-flats/tree/v2}{versioned supplement} contains the code, auxiliary Lean proofs and reproduction instructions.

\end{document}